\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Constrained degree-five Pell equations over characteristic-zero fields and a sharp Gaussian specialization minimum},pdfauthor={Robert Barritz}}
\newcommand{\K}{K}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Qq}{\mathbb Q}
\newcommand{\ii}{\mathrm i}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\title{Constrained degree-five Pell equations over characteristic-zero fields\\
and a sharp Gaussian specialization minimum}
\author{Robert Barritz\\{\small Prepared with substantive AI assistance}}
\date{Preprint version 1.0-candidate --- 26 October 2026}
\begin{document}
\maketitle
\begin{abstract}
We classify polynomial triples of exact degrees $(5,8,9)$ over fields of
characteristic zero for which $C^2-8Cx^3+6CxD+D^3$ is a nonzero constant.
The corresponding constrained Pell problem has thirteen reflection-symmetric
classes and one asymmetric class over an algebraically closed field. Its
symmetric residual algebra is explicitly a reduced (\'{e}tale)
$\mathbb Q$-algebra of dimension fifteen: two points have zero norm,
while the other thirteen lift to
original polynomial sources. We retain every exceptional elimination fiber
and describe descent through the roots of one degree-twelve polynomial and
the coefficient field's squareclasses. In particular, the former two-shape
classification over $\mathbb Q(\mathrm i)$ extends exactly to fields in
which that polynomial has no root.
For genuine Gaussian specializations of the $\mathbb Q(\mathrm i)$ class,
with exact radical orders $1,2,3$ and modulus height at most $B$, we prove
the sharp restricted minimum
$(2^{29}3^3)^{-1/5}B^{-21/10}+O(B^{-9/4})$, uniformly as models,
norms and presentations vary. Eventually every minimizer has unit norm
and belongs to the symmetric class. The classical symmetric construction
is credited to its predecessor; the complete field classification and
uniform Gaussian optimization are the subjects of this account.
\end{abstract}
\noindent\textbf{Assurance and edition status.}
The principal results retain \emph{candidate} status under AIM-R v2.6,
supported by written proofs, exact certificates and scoped AI review.
Section~\ref{sec:assurance} and the accompanying Verification and
Reproducibility Report identify the evidence, trust base and review scopes.
\medskip
\section{Introduction}

Polynomial identities can produce very small nonzero sums of radicals.
Their usefulness depends both on the identities and on the arithmetic
domain of their specializations. Here we study polynomials $x,D,C$ over
a characteristic-zero field $F$, of exact degrees $(5,8,9)$,
for which
\[
 \mathcal Q=C^2-8Cx^3+6CxD+D^3
\]
is a nonzero constant. The substitution $A=x^2-D$ turns this condition
into a polynomial Pell equation with an additional square constraint.
Our first result classifies this constrained polynomial class over every
such $F$, retaining its arithmetic squareclasses. Over
$K=\mathbb Q(\mathrm i)$ it has two shape types. Our second result
determines the sharp minimum of $|x+y-z|$ among its genuine
Gaussian specializations, where $y^2=A$, $z^3=C$, and the three summands
have exact minimal radical orders $1,2,3$.

The norm identity explains the approximation mechanism. For either
square root $y$ of $A$ and any cube root $z$ of $C$,
\begin{equation}\label{eq:product}
 \mathcal Q=
 \prod_{\epsilon=\pm1}\prod_{j=0}^{2}
       (x+\epsilon y-\omega^jz),\qquad
 \omega^2+\omega+1=0.
\end{equation}
Indeed, the product over the cube roots is $(x+\epsilon y)^3-C$;
multiplication over the two signs gives the displayed polynomial.
Consequently a nonzero norm excludes a zero additive residual on every
branch. In the models below, three of the other factors have leading
degree $5$ in the parameter and two have leading degree $3$. Their total
degree is $3\cdot5+2\cdot3=21$. The remaining factor therefore decays
with order $21$, while the Gaussian radicand height has leading degree
$10$. This accounts for the exponent $21/10$.

The completeness and uniformity assertions require more. We first
normalize over $F$ without extracting a root of a leading coefficient.
A differential consequence of the Pell identity gives a triangular
coefficient reconstruction. The remaining equations split according
to one coefficient of a quadratic auxiliary polynomial. In the
asymmetric branch, a two-by-two coefficient determinant produces an
ordinary chart and an exceptional chart. Exact polynomial membership
identities force the ordinary invariants; an exact unit identity
excludes the entire exceptional chart. Section~\ref{sec:asymmetric-classification}
explains the identities and the passage from their finite coefficient
verification to the characteristic-zero statement. In the parity branch,
an exact equality of polynomial ideals gives a reduced algebra of
dimension~15 and explicit polynomial coordinates for every point. Two
points have zero norm and are retained in the coefficient calculation,
but fail the nonzero-norm source condition. The other thirteen are the
rational symmetric point and twelve points indexed by the roots of a
degree-twelve polynomial $\Theta_{12}$.

Together with the two asymmetric points, the normalized chart over an
algebraic closure has seventeen distinct residual points, fifteen of
nonzero norm. Its source points give fourteen weighted affine classes
over $\mathbb C$: thirteen symmetric classes and one asymmetric class.
This is a count of geometric points and orbits, rather than a claim
about the length or reducedness of the full residual scheme. Over $F$,
each symmetric invariant retains the squareclasses of $F^*$; the
asymmetric sources form one orbit. The additional symmetric types
exist exactly when $\Theta_{12}$ has roots in $F$. It is irreducible
over $\mathbb Q$, $\mathbb Q(\mathrm i)$ and $\mathbb Q(\sqrt{-3})$,
and has exactly two real roots. Thus the two-type description over
$K$ is preserved, while over $\mathbb R$ there are seven orbits.
Theorem~\ref{thm:classification} states the equivalence precisely and
distinguishes $F$-orbits from $F$-points in the normalized chart.

For the minimum theorem, the model, its constant norm and its
presentation may all vary with the cutoff. Integrality and a
compactness argument make the fixed-model expansions uniform over
this larger domain. They give a strict penalty for nonunit symmetric
norms. The asymmetric orbit has a strictly larger sharp constant.
An elementary sum-of-two-squares construction fills the Gaussian
parameter radii from below and supplies outputs below every
sufficiently large cutoff. The result is
\[
 \delta_{\mathcal T}(B)
  =(2^{29}3^3)^{-1/5}B^{-21/10}+O(B^{-9/4}),
\]
and, eventually, exact equality with the symmetric-class minimum.
Theorem~\ref{thm:sharp-minimum} defines the domain and quantifiers.
The height uses complex modulus, rather than squared Gaussian norm.

The explicit symmetric family has an existing predecessor, and its
attribution matters to the interpretation of this account.
The symmetric construction has an explicit predecessor in the torsion
construction of Nicholls~\cite[Example~3.2.2, pp.~46--47]{Nicholls2018}.
His equations~(3.47)--(3.48) describe a component of genus-two curves
with a point of order~15. In that parametrization, setting
$A_{20}=1$ and $A_{22}=3-\ell/2$ gives the auxiliary family used here;
the additional square condition selects $\ell=-12$ in the normalization
of the present construction. Thus the explicit symmetric family is
presented as a specialization of a credited construction. Its appearance
alone is not the contribution asserted by this paper. The comparison
uses the symbolic component equations; it does not depend on the
numerical example printed subsequently in the thesis.

The ambient Pell--Abel problem has a much broader geometric theory.
Bogatyr\"ev and Gendron~\cite[Theorems~1.1--1.2]{BogatyrevGendron2025}
describe the orbifold structure and connected components of the complex
space with fixed degree of the squarefree Pell polynomial and fixed
degree of a primitive solution. Barroero, Capuano
and Zannier~\cite{BarroeroCapuanoZannier2021} study the corresponding
Betti maps and characterize powers of solutions by monodromy. These
results concern the ambient Pellian locus and its primitive solutions.
The problem here additionally imposes $H-A=3x^2$, keeps repeated-root
fibers in the source equations, and asks for the individual sources
and their descent to each characteristic-zero field. A classification
of connected components of the ambient complex locus does not by
itself enumerate this constrained locus or its field-dependent
squareclasses, nor determine Gaussian specialization heights.

The scope of the present classification is exactly the polynomial
class with degrees $(5,8,9)$ and nonzero constant
$\mathcal Q=C^2-8Cx^3+6CxD+D^3$. Its classification over $F$ retains
every $F$-root of $\Theta_{12}$ and every symmetric squareclass.
Over $K=\mathbb Q(\mathrm i)$ it has two shape types, rather than
two $K$-affine orbits. The subsequent minimization is over genuine
Gaussian outputs of this entire class, allowing its models and constant
norms to vary with the height bound. The sharp constant therefore
belongs to this specified specialization domain. It is not a global
minimum for arbitrary mixed square and cube radicals, and no
classification in higher degree is claimed. The closest comparisons
above identify the mathematical distinction at issue; the targeted
primary-source comparison does not constitute an exhaustive priority
determination or establish that no equivalent classification exists.

There is a classical comparison with Hall's problem of small nonzero
integer differences $|X^3-Y^2|$. Polynomial cancellation and Pell
specialization already play central roles in that subject: the
polynomial setting is represented by Stothers' work on polynomial
identities~\cite{Stothers1981}, and Danilov constructed infinite
integer families by Pell-type methods~\cite{Danilov1982}.
Elkies~\cite[Section~4]{Elkies2000} explains the distinction between
polynomial and Fermat--Pell families in Hall's problem and also develops
a lattice-reduction approach to finding close rational points.
These are precedents for the cancellation mechanism and the use of
Pell families, rather than a priority claim for either idea here.

The present question imposes the specific simultaneous conditions
$E^2-AH^2=Q\ne0$ and $H-A=3x^2$, together with exact degrees
$(\deg x,\deg D,\deg C)=(5,8,9)$ over a characteristic-zero field.
It then specializes the classification to $\mathbb Q(\mathrm i)$ and
minimizes a mixed square/cube radical residual over genuine
Gaussian outputs, using the modulus of the radicands as height and
allowing the model and its constant norm to vary. This is a different
arithmetic domain and optimization problem from the integer quantity
$|X^3-Y^2|$. The comparison supplies context; no Hall bound or
Davenport--Stothers theorem is used as a substitute for the
classification or uniform minimization proved here.

The principal statements are presented as candidate results under
AIM-R v2.6~\cite{AIMR26}. Their support combines written arguments,
exact coefficient certificates and scoped proof-aware AI review.
The final section describes the earned assurance and remaining
boundaries. The unrestricted mixed-radical minimum remains a separate
problem.

\section{The constrained polynomial Pell problem}
\label{sec:classification-statement}

Let $F$ be a field of characteristic zero.  We reserve $\K=\Qq(\ii)$
for the Gaussian specialization and write $\Z[\ii]$ for its integers.
The degree of a polynomial always means its exact degree.  We study
triples $x,D,C\in F[t]$ satisfying
\begin{equation}\label{eq:polynomial-target}
 (\deg x,\deg D,\deg C)=(5,8,9),\qquad
 \mathcal Q=C^2-8Cx^3+6CxD+D^3\in F^*.
\end{equation}
The condition that $\mathcal Q$ is a nonzero constant is essential.  Set
\begin{equation}\label{eq:pell-variables}
 A=x^2-D,\qquad H=4x^2-D,\qquad E=C-4x^3+3xD.
\end{equation}
Expansion gives
\begin{equation}\label{eq:constrained-pell}
 E^2-AH^2=\mathcal Q,\qquad H-A=3x^2.
\end{equation}
Thus the problem is a polynomial Pell equation with an additional square
condition and prescribed degrees.  The additional condition matters: a
classification of polynomial Pell equations alone need not classify
\eqref{eq:polynomial-target}.

The operations used below are an invertible affine change of $t$ over
$F$ and the weighted scaling
\begin{equation}\label{eq:weighted-scaling}
 (x,D,C)\longmapsto(\lambda x,\lambda^2D,\lambda^3C),
 \qquad \lambda\in F^*.
\end{equation}
They preserve the degrees and multiply $\mathcal Q$ by $\lambda^6$.
They also send $(A,H,E)$ to $(\lambda^2A,\lambda^2H,\lambda^3E)$.
The word ``shape'' in the following theorem refers to the normalized
coefficient relations that are displayed, rather than to an assertion
that the symmetric locus is a single affine orbit.
The nonzero norm forces $\gcd(E,H)=1$, so differentiation of
\eqref{eq:constrained-pell} gives $H\mid E'$.  The auxiliary polynomial
in the theorem is therefore well defined by
\begin{equation}\label{eq:W-definition}
 W=\frac{E'}H+3x'.
\end{equation}

Write $\Theta_{12}(F)=\{\theta\in F:\Theta_{12}(\theta)=0\}$, where
$\Theta_{12}$ is the explicit polynomial in \eqref{eq:T12-data}.
The rational polynomials $\mathfrak P_\Theta,\mathfrak R_\Theta$ are given
by the coefficient table in Section~\ref{sec:coordinate-maps}.  Set
\[
 \mathfrak P(1/48)=7/48,\quad \mathfrak R(1/48)=1/256,\qquad
 (\mathfrak P(\theta),\mathfrak R(\theta))=
 (\mathfrak P_\Theta(\theta),\mathfrak R_\Theta(\theta))
 \quad(\theta\in\Theta_{12}(F)).
\]

\begin{theorem}[Classification over a characteristic-zero field]\label{thm:classification}
Every triple satisfying \eqref{eq:polynomial-target} has, after the
operations above, a monic depressed expression
\begin{equation}\label{eq:normalized-xW}
 x=t^5+pt^3+qt^2+rt+s,\qquad W=ut^2+vt+w,\qquad u\ne0.
\end{equation}
On the reflection-symmetric locus, $\theta$ denotes the invariant $w/u^2$.
The proof writes this same coordinate as $J$ in the parity algebra and as
$\zeta$ in the temporary normalized coordinates: $\theta=J=\zeta=w/u^2$.
Its coefficients have exactly one of the following forms:
\begin{align}
 &q=s=v=0,\quad p=u\mathfrak P(\theta),\quad
 r=u^2\mathfrak R(\theta),\notag\\
 &w=u^2\theta,\quad\theta\in\{1/48\}\cup\Theta_{12}(F);
                                                        \label{eq:parity-shape-general}\\
 &uv\ne0,\qquad p=\frac7{30}u,\quad q=\frac3{70}v,\quad
 r=\frac{93}{8000}u^2,\notag\\
 &s=\frac{131}{157500}uv,\quad w=\frac{37}{1200}u^2,\quad
 v^2=-\frac{147}{3200}u^3.                            \label{eq:asymmetric-shape}
\end{align}
In each case $D,C$ are uniquely determined by the rational reconstruction
in Section~\ref{sec:differential-reduction}, and every displayed choice
occurs.  In the first case every $u\in F^*$ is allowed.  Two such triples
are in the same weighted affine orbit over $F$ precisely when their
$\theta$ values agree and their $u$ values have the same squareclass.
The asymmetric locus is one $F$-orbit, with $u\in-6(F^*)^2$.
Consequently the orbit set is
\begin{equation}\label{eq:F-orbit-set}
 \bigl(\{1/48\}\cup\Theta_{12}(F)\bigr)
       \times F^*/(F^*)^2\ \sqcup\ \{\mathrm a\}.
\end{equation}
Over an algebraic closure the $u=1$ chart has $17$ distinct residual
points, of which $15$ have nonzero norm; these targets give $14$ weighted
affine orbits.  The parity quotient alone is reduced of degree $15$.
No length or reducedness assertion for the full residual scheme is made.
\end{theorem}

\begin{corollary}[The Gaussian two-shape classification]\label{cor:gaussian-classification}
For $F=\K=\Qq(\ii)$, the first alternative is exactly
\begin{equation}\label{eq:symmetric-shape}
 v=q=s=0,\qquad p=\frac7{48}u,\quad r=\frac1{256}u^2,
 \quad w=\frac1{48}u^2,\qquad u\in\K^*.
\end{equation}
Together with \eqref{eq:asymmetric-shape} these are the two normalized
shape types, retaining every symmetric squareclass.  More generally the
same two-shape conclusion holds over $F$ if and only if
$\Theta_{12}(F)=\varnothing$.  This includes $\Qq$ and
$\Qq(\sqrt{-3})$ as well as $\K$.
\end{corollary}

Here are explicit rational models for the two alternatives of
Corollary~\ref{cor:gaussian-classification}.  For $\nu\in F^*$, put
\begin{equation}\label{eq:symmetric-model}
\begin{aligned}
 X_\nu(\tau)&=576\nu^{-2}\tau^5-168\nu^{-1}\tau^3+9\tau,\\
 D_\nu(\tau)&=-110592\nu^{-3}\tau^8
  +36864\nu^{-2}\tau^6-3456\nu^{-1}\tau^4+96\tau^2+\nu,\\
 C_\nu(\tau)&=-884736\nu^{-3}\tau^9
  +331776\nu^{-2}\tau^7-41472\nu^{-1}\tau^5
  +2304\tau^3-48\nu\tau.
\end{aligned}
\end{equation}
Their norm is $\mathcal Q=\nu^3$, and their degrees are $(5,8,9)$.
The associated $A_\nu=X_\nu^2-D_\nu$ has leading coefficient
$331776\nu^{-4}$.  The coefficient must retain $\nu^{-4}$ when
$\nu$ is not a unit.  The member $\nu=1$ is a convenient integral
model.  This symmetric construction has an auxiliary predecessor in
Nicholls's thesis~\cite{Nicholls2018}; the paper's contribution is the
specified classification and Gaussian optimization, rather than a claim
that this polynomial family first appears here.

For the other type, put
\begin{equation}\label{eq:asymmetric-model}
\begin{aligned}
 X_{\rm a}(n)&=16n^5+16n^4-16n^3-10n^2+5n+1,\\
 D_{\rm a}(n)&=-256n^8-256n^7+384n^6+320n^5-208n^4
                 -144n^3+32n^2+20n+3,\\
 C_{\rm a}(n)&=-512n^9+1152n^7-192n^6-864n^5
                 +144n^4+264n^3-36n-10.
\end{aligned}
\end{equation}
Full polynomial expansion gives $\mathcal Q=27$.  Its leading
coefficients are $16,-256,-512$, so again the degrees are exact.
Both norm identities can be checked directly from these displayed
polynomials; neither requires a root search or a modular lifting argument.

The proof replaces the Pell equation by a reversible differential
system with eight residual equations.  On $v=0$, two integer membership
identities force $q=s=0$; an equality of ideals then gives every parity
point and separates the zero-norm component.  On $v\ne0$, a unit identity
excludes the exceptional determinant fiber and four further membership
identities determine all invariants.  Polynomial coordinate maps and a
root-free descent turn this geometric calculation into the orbit statement
over the original field.  This last step retains the arithmetic information
that would be lost by setting $u=1$ directly over $F$.

\section{A reversible differential coefficient reduction}
\label{sec:differential-reduction}

For the polynomial $W$ defined above, substitution of
\eqref{eq:pell-variables} yields
\begin{align}
 C'&=HW-3xD',                                        \label{eq:first-differential}\\
 \mathcal R&=2EW-6Cx'+3(2x^2-D)D'=0,                 \label{eq:residual-definition}\\
 \mathcal Q'&=H\mathcal R.                            \label{eq:differential-equivalence}
\end{align}
Conversely, \eqref{eq:first-differential} and $\mathcal R=0$ make
$\mathcal Q$ constant by \eqref{eq:differential-equivalence}.  Its
nonvanishing must still be imposed.  This distinction prevents a
zero-norm solution of a residual system from being counted as a target.

If $a$ is the leading coefficient of $x$, the weighted scaling with
$\lambda=a^{-1}$ makes $x$ monic without extracting a root of $a$.
A translation then removes its coefficient of $t^4$.  These are reversible
operations over $F$.  In these coordinates $\deg H=10$, whereas
$\deg(xD')=12$ and $\deg C'=8$.  Equation
\eqref{eq:first-differential} forces $\deg W=2$ and its leading
coefficient is $u=6\operatorname{lc}(D)\ne0$.  Thus $u=0$ lies outside
the stated exact-degree domain; no assertion about an unsaturated $u=0$
residual fiber is used.  This proves \eqref{eq:normalized-xW}.

Write $D=\sum_{j=0}^8d_jt^j$.  The coefficients of degrees $12,11,10,9$
in $HW-3xD'$ vanish successively and give
\begin{align}\label{eq:leading-D}
 d_8&=u/6,&d_7&=4v/21,\\
 d_6&=2(w+pu)/9-u^2/108,&
 d_5&=4(qu+pv)/15-uv/42.\notag
\end{align}
Keep $d_4,d_3,d_2,d_1,d_0,c_0$ temporarily independent and define
\begin{equation}\label{eq:C-reconstruction}
 C=c_0+\int_0^t(HW-3xD')\,dt.
\end{equation}
This is a polynomial of degree at most nine.  Put
$\mathcal R_j=[t^j]\mathcal R$.  At this stage, without assuming that
the norm is constant or nonzero, the displayed degrees give
$\deg\mathcal Q\le24$: the four terms defining it have degrees at most
$18,24,22,24$.  Since \eqref{eq:C-reconstruction} enforces
\eqref{eq:first-differential}, the identity
$\mathcal Q'=H\mathcal R$ holds.  With $\deg H=10$, it follows that
$\deg\mathcal R\le23-10=13$ (or $\mathcal R=0$).
This accounts for the cancellation of every higher coefficient after
\eqref{eq:leading-D} has been imposed.  The six
following equations determine the six remaining coefficients in order:
\begin{equation}\label{eq:triangular-table}
\begin{array}{c|rrrrrr}
 \text{equation}&\mathcal R_{13}&\mathcal R_{12}&\mathcal R_{11}
                  &\mathcal R_{10}&\mathcal R_7&\mathcal R_4\\
 \text{unknown}&d_4&d_3&d_2&d_1&d_0&c_0\\
 \text{coefficient}&64&207/4&264/7&21&12u&-30
\end{array}
\end{equation}
The last row is the coefficient of the indicated unknown after earlier
substitutions.  At every step it is independent of that unknown, and all
higher residual coefficients are independent of the current unknown.
Thus the rule is unambiguous: set that unknown to zero in the current
residual, negate, and divide by its listed coefficient.  Every denominator
introduced is a nonzero rational number or a power of the already
nonzero $u$.  Later choices cannot invalidate an earlier equation.
These are polynomial identities in the initial coefficient ring, not
rank assertions from a numerical specialization.

The first step also gives
\begin{equation}\label{eq:leading-C}
 \mathcal R_{13}=u^3/36-48[t^9]C,
 \qquad [t^9]C=u^3/1728\ne0.
\end{equation}
Together with $d_8=u/6$, this proves that the reconstructed degrees are
exactly eight and nine.  After all six substitutions, let
\begin{equation}\label{eq:complete-residual-system}
 F_j(p,q,r,s,u,v,w)=\mathcal R_j,
 \qquad j\in \mathcal J:=\{9,8,6,5,3,2,1,0\}.
\end{equation}
These are explicitly defined rational polynomials in
$\Qq[p,q,r,s,u,v,w,u^{-1}]$ by
\eqref{eq:leading-D}--\eqref{eq:triangular-table}.  No choice of a
solution or of a branch enters their definition.  Define also
\begin{equation}\label{eq:G-definition}
 G=c_0^2-8c_0s^3+6c_0sd_0+d_0^3,
\end{equation}
with the same forced substitutions.  The target is now equivalent to
\begin{equation}\label{eq:exact-parameter-predicate}
 p,q,r,s,u,v,w\in F,\quad u\ne0,\quad
 F_j=0\ (j\in \mathcal J),\quad G\ne0.
\end{equation}
Necessity has been proved above.  For sufficiency all fourteen
coefficients of $\mathcal R$ vanish: six by construction and the other
eight by \eqref{eq:exact-parameter-predicate}.  Equations
\eqref{eq:first-differential} and \eqref{eq:differential-equivalence}
then give $\mathcal Q=\mathcal Q(0)=G\ne0$, and
\eqref{eq:leading-C} gives the required degrees.  Undoing the original
scaling and translation recovers precisely the unnormalized target.

A further parameter scaling $t\mapsto\eta t$, followed by weighted
scaling $\eta^{-5}$, sends
\begin{equation}\label{eq:shape-weights}
 (p,q,r,s,u,v,w)\longmapsto
 (\eta^{-2}p,\eta^{-3}q,\eta^{-4}r,\eta^{-5}s,
  \eta^{-2}u,\eta^{-3}v,\eta^{-4}w).
\end{equation}
The residuals themselves have the corresponding weighted homogeneity,
not merely an invariant zero set.  Give $t$ weight one and
$(p,q,r,s,u,v,w)$ weights $(2,3,4,5,2,3,4)$.  Then $x,D,C,E,H,W$
have total weights $5,10,15,15,10,4$, respectively.  Each term of
$\mathcal R=2EW-6Cx'+3(2x^2-D)D'$ has total weight nineteen.
The unique forced reconstruction respects these weights, so each $F_j$
has coefficient weight $19-j$ in the localized coefficient ring.
In particular, under \eqref{eq:shape-weights},
\begin{equation}\label{eq:residual-weight-covariance}
 F_j(\eta^{-2}p,\eta^{-3}q,\eta^{-4}r,\eta^{-5}s,
     \eta^{-2}u,\eta^{-3}v,\eta^{-4}w)
   =\eta^{j-19}F_j(p,q,r,s,u,v,w).
\end{equation}
Equivalently the whole residual scales as
$\mathcal R_\eta(t)=\eta^{-19}\mathcal R(\eta t)$.
These are identities of the recursive construction and require neither
$F_j=0$ nor $G\ne0$.
Consequently the squareclass of $u$ is invariant under these $F$
operations.  Setting $u=1$ over $F$ at this stage would lose possible
targets.  We use such a normalization only temporarily over an algebraic
closure and explicitly descend its consequences.

\section{The reflection-symmetric locus}
\label{sec:symmetric-classification}

Choose temporarily $\eta^2=u$ in an algebraic closure.  The scaled
coordinates are
\[
 P=p/u,\quad Q_0=q/\eta^3,\quad R_0=r/u^2,\quad
 S_0=s/\eta^5,\quad V=v/\eta^3,\quad \zeta=w/u^2.
\]
The subscripted symbols distinguish scalar coordinates from the norm
and from the residual polynomial.  Apply the six-step reconstruction at
$u=1$, and replace each remaining residual by its primitive integer
multiple.  Here ``primitive'' means clearing its rational coefficient
denominators and dividing their common positive integer content; this
changes its zero set by no condition.  Write these eight rows as
$f_j(P,Q_0,R_0,S_0,V,\zeta)$, $j\in \mathcal J$.

On $V=0$ the accompanying exact data give polynomial identities
\begin{align}\label{eq:vzero-identities}
 M_qQ_0&=\sum_{j\in \mathcal J}N_j
       f_j(P,Q_0,R_0,S_0,0,\zeta),\\
 M_sS_0&=\sum_{j\in \mathcal J}L_j
       f_j(P,0,R_0,S_0,0,\zeta),\notag
\end{align}
where $M_q,M_s$ are positive integers and all multipliers are integer
polynomials.  The first identity has total degree at most nine and
505 multiplier monomials; the second has degree at most six and 35
multiplier monomials.  They are equalities of full polynomials.  At any
common zero with $V=0$, the first forces $Q_0=0$ and the second forces
$S_0=0$.  There is no division by either coordinate and hence no omitted
zero-coordinate boundary.  Since $\eta\ne0$, this proves $q=s=0$ in the
original field.  This step works over every characteristic-zero field
and does not use $G\ne0$.

With $q=s=v=0$, triangular uniqueness forces $D$ even and $C$ odd.
Indeed, setting the remaining odd coefficients $d_3,d_1,c_0$ to zero
makes $\mathcal R$ odd; the equations of degrees $12,10,4$ with the
nonzero coefficients in \eqref{eq:triangular-table} force those values.
Only residuals of degrees $9,5,3,1$ remain.  Crucially, their normalized
coordinates
\[
 P=p/u,\qquad R_0=r/u^2,\qquad J=w/u^2
\]
belong to $F$ even when $\eta$ does not.  Here $J$ is a scalar coordinate,
distinct from the residual-degree index set $\mathcal J$.
For odd $x,C$ and even $D$,
normalizing coefficients uses only integer powers:
\begin{equation}\label{eq:parity-coefficient-map}
 \widehat x_j=u^{-(5-j)/2}x_j\ (j\text{ odd}),\quad
 \widehat D_j=u^{-(10-j)/2}D_j\ (j\text{ even}),\quad
 \widehat C_j=u^{-(15-j)/2}C_j\ (j\text{ odd}).
\end{equation}
This coefficient map is defined over $F$ and has the indicated inverse
for every $u\in F^*$.  It need not be an affine parameter change over
$F$.  Its norm scales by $u^{-15}$.

The parity equations admit a field-uniform description.  Let
$\Phi_9,\Phi_5,\Phi_3,\Phi_1$ be the four residuals obtained by the
reconstruction at $(p,q,r,s,u,v,w)=(P,0,R_0,0,1,0,J)$.
For example,
\begin{align}\label{eq:parity-first-equation}
746496\Phi_9={}&6912(528J-192P-13)R_0
 +331776P^3-995328P^2J+23040P^2\notag\\
 &+663552PJ^2+39168PJ-4224P-322560J^2+21120J-113.
\end{align}
Let $I\subset\Qq[P,R_0,J]$ be the ideal generated by the primitive
integer multiples of these four rows.  Put
\begin{equation}\label{eq:parity-eliminant}
 F_{15}(J)=\operatorname{monic}\bigl(
 (48J-1)(9216J^2-96J+7)\Theta_{12}(J)\bigr).
\end{equation}
Here $\operatorname{monic}$ means division by the nonzero rational leading
coefficient.  There are rational polynomials $P_{14},R_{14}$ of degree at
most $14$, specified without ambiguity by the component congruences in
Section~\ref{sec:coordinate-maps}, for which the exact equality is
\begin{equation}\label{eq:parity-ideal-equality}
 I=(P-P_{14}(J),\ R_0-R_{14}(J),\ F_{15}(J)).
\end{equation}
Thus every root of $F_{15}$ has exactly one lift.  No coordinate
or variable polynomial is divided out in this equality.

For clarity, the certificate proves both containments, rather than just
reporting a computed basis.  Its first four nodes are the four residuals
made primitive after setting $q=s=v=0$ in the $u=1$ reconstruction.
Each later node $h_k$ in a $46$-node directed acyclic
graph is supplied with an identity
$h_k=\sum_{\ell<k}a_{k\ell}h_\ell$, with all
$a_{k\ell}\in\Qq[P,R_0,J]$.  Explicit final combinations give the three
right-hand generators of \eqref{eq:parity-ideal-equality}.  Induction on
$k$ puts these generators in $I$.  Independently, substitution
$P=P_{14}(J),R_0=R_{14}(J)$ followed by univariate division by $F_{15}$
gives zero for each original row.  The kernel of this substitution into
$\Qq[J]/(F_{15})$ is exactly the displayed graph ideal, proving the other
containment.  The accompanying \texttt{ideal\_certificate.json} and
\texttt{check\_certificate.py} encode and replay these full coefficient
identities using rational arithmetic; intentional coefficient corruption
is rejected.  The original rows are also independently reconstructed from
\eqref{eq:leading-D}--\eqref{eq:triangular-table}, so this calculation is
bound to the differential problem.  These finite polynomial equalities
remain equalities after extension to every characteristic-zero field.
No assumption about a numerical point, a modular lift, or the uniqueness
of a computer algebra output enters this implication.

The factor $F_{15}$ is squarefree.  Accordingly
$\Qq[P,R_0,J]/I\simeq\Qq[J]/(F_{15})$ is reduced of dimension $15$
as a $\Qq$-vector space.  Its three components have the following exact
interpretation, obtained by reconstructing $D,C$ and the original norm:
\begin{equation}\label{eq:parity-component-table}
\begin{array}{c|c|c|c}
 \text{condition on }J& P&R_0& G\\ \hline
 J=1/48&7/48&1/256&-1/1196698744784701882368\\
 9216J^2-96J+7=0&4J&J/18-5/1728&0\\
 \Theta_{12}(J)=0&\mathfrak P_\Theta(J)&\mathfrak R_\Theta(J)&\ne0
\end{array}
\end{equation}
On the quadratic component $d_0=0$, hence $G=d_0^3=0$; its two roots
are $1/192\pm\sqrt{-3}/64$.  They are genuine residual points but fail
the target condition.  On the last component the computed norm polynomial
has $\gcd(G,\Theta_{12})=1$, proving nonvanishing at every root, rather
than just at one selected embedding.  All components retain
$d_8=1/6$ and $[t^9]C=1/1728$, so their degrees remain exactly $(5,8,9)$.
The same reconstruction gives $d_0=-1/10616832$ at the rational point.

This also settles the division and projection boundaries over every
characteristic-zero field.  Define
$L=528J-192P-13$.  Exact univariate Euclidean divisions give
\begin{align}\label{eq:parity-empty-fibers}
 \gcd\bigl(F_{15},528J-192P_{14}(J)-13\bigr)&=1,\\
 \gcd\bigl(F_{15},8515584J^3-1596672J^2+44496J+1249\bigr)&=1.\notag
\end{align}
A gcd of one supplies a Bezout identity and is preserved by field
extension.  Hence the original $L=0$ fiber is empty, and the displayed
cubic, which appears in a coarser resultant projection, has no original
lift.  In particular neither an $L$ denominator nor a projected root is
silently discarded.  The zero-norm quadratic is retained until $G\ne0$
is explicitly imposed.  This gives precisely the $13$ geometric parity
targets in \eqref{eq:parity-shape-general}.  Reversing
\eqref{eq:parity-coefficient-map} defines them over $F$ for every $u\ne0$
and scales the norm by $u^{15}$.  This is a root-free construction even
when $\sqrt u\notin F$.

The parity locus has an intrinsic reflection interpretation.  Suppose
$A$ is even and choose a Laurent square root $\Sigma_\infty$ at infinity
over an algebraic closure.  For any Pell pair of degrees
$(\deg E,\deg H)=(15,10)$ with nonzero constant norm, choose the sign of
$H$ so that $E/H$ has the leading term of $\Sigma_\infty$.  Then
\[
 \frac EH-\Sigma_\infty
 =\frac{\mathcal Q}{H(E+H\Sigma_\infty)}=O(t^{-25}).
\]
For two such pairs, $E_1H_2-E_2H_1=O(t^{-5})$.  Being a polynomial,
it vanishes.  Coprimality makes the pairs constant multiples, and equality
of norms restricts the multiple to $\pm1$.  Apply this to
$(E(-t),-H(-t))$.  The multiple $+1$ would make $E$ even, contrary to
$\deg E=15$; thus $E$ is odd and $H$ even.  From $H-A=3x^2$ we get
$x(-t)^2=x(t)^2$, and the factorization forces $x(-t)=\pm x(t)$.
Degree five excludes the plus sign, so $x$ is odd; $D$ is even and $C$
odd.  If $A$ is symmetric about a center, that center is
$t_c=-[t^9]A/(10[t^{10}]A)\in F$, and translation reduces to this case.
Conversely the parity triples have even $A$.  Thus all $13$ parity
invariant types are reflection-symmetric, including nonsquarefree $A$.

The explicit model \eqref{eq:symmetric-model} describes the rational
parity component.  Let $a$ be the leading coefficient of the centered
$x$ in that component and let $u$ be its monic normalized parameter.
Then
\[
 x=a(t^5+7ut^3/48+u^2t/256),\qquad
 \nu=D(0)=-a^2u^5/10616832\ne0.
\]
Put $\kappa=au^2/2304\in F^*$.  The coefficients of
$X_\nu(\kappa t)$ are exactly those of this $x$.
Reconstruction uniqueness gives
$(x,D,C)=(X_\nu,D_\nu,C_\nu)(\kappa t)$.
Restoring the center replaces $t$ by $t-t_c$; conversely every such model
satisfies the original target by its displayed norm identity.  These
formulas establish both directions over $F$ for this component, without
asserting that it exhausts the larger-field parity locus.

\section{The asymmetric type and descent over the coefficient field}
\label{sec:asymmetric-classification}

Assume now $v\ne0$ and define root-free invariants
\begin{equation}\label{eq:asymmetric-invariants}
 P=p/u,\quad R_0=r/u^2,\quad \zeta=w/u^2,\quad
 a_0=q/v,\quad b_0=s/(uv),\quad \chi=v^2/u^3\ne0.
\end{equation}
All six belong to the original coefficient field.  To define their
equations exactly, use the primitive $u=1$ rows $f_j$ from the preceding
section and substitute $Q_0=a_0V$, $S_0=b_0V$.  Every monomial of $f_j$
has $Q_0,S_0,V$ total parity $\epsilon_j=(j+1)\bmod2$.
Divide by $V^{\epsilon_j}$ and replace $V^2$ by $\chi$; the result is a
polynomial, since no negative exponent occurs.  Remove its rational
content and denote the row by
$\psi_j(P,R_0,\zeta,a_0,b_0,\chi)$.
Equivalently, a monomial $P^eQ_0^fR_0^gS_0^kV^\ell \zeta^m$
becomes $P^eR_0^g\zeta^ma_0^fb_0^k\chi^{(f+k+\ell-\epsilon_j)/2}$.
This explains why the temporary square root of $u$ has disappeared.
For $uv\ne0$, the eight $\psi_j=0$ are equivalent to the eight original
residual conditions.

The rows indexed by nine and eight are jointly linear in $R_0,b_0$:
\begin{align}\label{eq:cramer-rows}
 \psi_9&=a_RR_0+a_bb_0+a_c,&
 \psi_8&=b_RR_0+b_bb_0+b_c.
\end{align}
The explicit primitive forms of these two rows, obtained from the same
recursive definitions, provide a starting point for forming the
determinant by hand:
\paragraph{Explicit starting rows.}
The coefficients of the two linear rows above are the following exact integer polynomials.
They use the same primitive normalization as the accompanying certificate; thus they allow the determinant to be formed directly.
\begingroup\small
\begin{equation*}\begin{aligned}
a_R={}&-325140480P+894136320\zeta+371589120\chi
\\ &-22014720
\end{aligned}\end{equation*}
\begin{equation*}\begin{aligned}
a_b={}&1103155200\chi
\end{aligned}\end{equation*}
\begin{equation*}\begin{aligned}
a_c={}&81285120P^{3}-243855360P^{2} \zeta-111476736P^{2} \chi
\\ &+5644800P^{2}+162570240P \zeta^{2}+9596160P \zeta
\\ &-548093952P a_0 \chi+13639680P \chi-1034880P
\\ &-79027200\zeta^{2}+534159360\zeta a_0 \chi-68198400\zeta \chi
\\ &+5174400\zeta-146313216a_0^{2} \chi-22014720a_0 \chi
\\ &+6470400\chi-27685
\end{aligned}\end{equation*}
\begin{equation*}\begin{aligned}
b_R={}&-235726848P+298045440\zeta-113799168a_0
\\ &-53061120
\end{aligned}\end{equation*}
\begin{equation*}\begin{aligned}
b_b={}&-142248960P+592704000\zeta+203212800\chi
\\ &-32845680
\end{aligned}\end{equation*}
\begin{equation*}\begin{aligned}
b_c={}&56222208P^{3}-79930368P^{2} \zeta+90091008P^{2} a_0
\\ &+15824256P^{2}-208631808P \zeta a_0-3593856P \zeta
\\ &-93477888P a_0 \chi+19411056P a_0+912384P \chi
\\ &-2346316P+94832640\zeta^{2} a_0-29352960\zeta^{2}
\\ &-31018176\zeta a_0+11124960\zeta-103638528a_0^{2} \chi
\\ &-19305216a_0 \chi-14406a_0+2753280\chi
\\ &-185465
\end{aligned}\end{equation*}
\endgroup

Their coefficients are polynomials in $(P,\zeta,a_0,\chi)$, and
$a_b=1103155200\chi\ne0$.  Define
\begin{equation}\label{eq:cramer-definitions}
 \Delta=a_Rb_b-b_Ra_b,\qquad
 R_N=a_bb_c-b_ba_c,\qquad B_N=b_Ra_c-a_Rb_c.
\end{equation}
The two Cramer identities
$a_RR_N+a_bB_N+a_c\Delta=0$ and
$b_RR_N+b_bB_N+b_c\Delta=0$ hold as full polynomials.  Up to a nonzero
rational scalar, $\Delta$ is
\begin{align}\label{eq:primitive-determinant}
 \mathfrak d={}&5419008P^2-37481472P\zeta+16533504P\chi+1618176P\notag\\
 &+62092800\zeta^2+8570880\zeta\chi-4969776\zeta
   +14708736a_0\chi\notag\\
 &+8847360\chi^2+4904064\chi+84721.
\end{align}
One cannot divide by this determinant until its zero locus is treated.

Regard $\Delta$ as a polynomial in $\chi$ and divide by its nonzero rational
leading coefficient to obtain a monic quadratic $\mathfrak m(\chi)$.  Work in the
variable order $(\chi,P,R_0,\zeta,a_0,b_0)$.  For each $j\in \mathcal J$ and
$e\in\{0,1\}$, let
\begin{equation}\label{eq:boundary-rows}
 g_{j,e}=\operatorname{prim}\bigl(
  \operatorname{rem}_{\mathfrak m(\chi)}(\chi^e\psi_j)\bigr).
\end{equation}
Monic division introduces no variable denominator.  Any common zero
of the original rows with $\Delta=0$ annihilates all sixteen rows
$g_{j,e}$.  The exact boundary certificate is an identity
\begin{equation}\label{eq:boundary-unit-identity}
 M=\sum_{j\in \mathcal J}\sum_{e=0}^1N_{j,e}g_{j,e},\qquad
 M\in\Z_{>0},
\end{equation}
where $N_{j,e}\in\Z[\chi,P,R_0,\zeta,a_0,b_0]$, each has $\chi$ degree zero,
the products have total degree at most eleven, and the multipliers
contain altogether 3746 monomials.  Evaluation at a putative common zero
would give $M=0$.  Therefore the determinant-zero branch has no
characteristic-zero point.  This exclusion is stronger than needed:
it does not require $\chi\ne0$ or nonzero norm.

On $\Delta\ne0$, equations \eqref{eq:cramer-rows} are equivalent to
$R_0=R_N/\Delta$, $b_0=B_N/\Delta$.  For each remaining row let
$m_j$ be its largest total degree in $R_0,b_0$, and define
\begin{equation}\label{eq:projected-rows}
 T_j=\operatorname{prim}\left(
 \Delta^{m_j}\psi_j(P,R_N/\Delta,\zeta,a_0,B_N/\Delta,\chi)
 \right),\qquad j\in \mathcal J\setminus\{9,8\}.
\end{equation}
These are six integer polynomials in $(P,\zeta,a_0,\chi)$ of degrees
$13,13,12,10,9,8$.  On the ordinary locus their vanishing is equivalent
to the original residual conditions.  The accompanying data supply four
integer polynomial identities
\begin{equation}\label{eq:ordinary-membership-identities}
 M_i(\chi\mathfrak d)^3L_i=\sum_{j\in \mathcal J\setminus\{9,8\}}N_{i,j}T_j,
 \quad M_i\in\Z_{>0},\quad 0\le i\le3,
\end{equation}
where
\[
 (L_0,L_1,L_2,L_3)=(30P-7,1200\zeta-37,70a_0-3,3200\chi+147).
\]
Each complete product has degree at most twenty, and each identity has
4372 multiplier monomials.  Since $\chi\mathfrak d\ne0$, these identities
force all four $L_i$ to vanish.  Cramer substitution then gives
\begin{equation}\label{eq:asymmetric-point}
 (P,R_0,\zeta,a_0,b_0,\chi)=
 \left(\frac7{30},\frac{93}{8000},\frac{37}{1200},
       \frac3{70},\frac{131}{157500},-\frac{147}{3200}\right).
\end{equation}
At this point the unscaled determinant is
$-268492067020800\ne0$, and all eight $\psi_j$ vanish.
Restoring \eqref{eq:asymmetric-invariants} proves precisely
\eqref{eq:asymmetric-shape}.  The necessity argument here is valid over
every characteristic-zero field; it has not used nonzero norm.

To prove actual existence and the asserted $F$ orbit statement, center
and normalize the explicit model \eqref{eq:asymmetric-model} by setting
\begin{equation}\label{eq:asymmetric-centered-model}
 x_0(t)=\frac1{16}X_{\rm a}(t-1/5),\quad
 D_0(t)=\frac1{256}D_{\rm a}(t-1/5),\quad
 C_0(t)=\frac1{4096}C_{\rm a}(t-1/5).
\end{equation}
It has $u_0=-6$, $v_0=63/20$, $w_0=111/100$, satisfies all original
residuals, and has norm $27/16^6\ne0$.  This direct original-equation
check supplies the existence that elimination by itself does not supply.
For any $F$ point of \eqref{eq:asymmetric-shape}, define
\begin{equation}\label{eq:root-free-alpha}
 \alpha=\frac{v/u}{v_0/u_0}=-\frac{40v}{21u}\in F^*.
\end{equation}
The relation for $v^2$ gives $\alpha^2=u/u_0$ and
$\alpha^3=v/v_0$.  Every coefficient in
\eqref{eq:asymmetric-shape} then has the appropriate integer weight
from \eqref{eq:shape-weights}.  By reconstruction uniqueness the full
triple is
\begin{equation}\label{eq:asymmetric-descent}
 x(t)=\alpha^5x_0(t/\alpha),\quad
 D(t)=\alpha^{10}D_0(t/\alpha),\quad
 C(t)=\alpha^{15}C_0(t/\alpha).
\end{equation}
The inverse uses $\alpha^{-1}$, so this is an actual invertible
$F$ operation.  Restoring the first scaling and translation proves
that every asymmetric target lies in the orbit of
\eqref{eq:asymmetric-model}; the converse follows from its norm identity.
In particular the condition on $u$ is the squareclass $[-6]$, since
$-147/3200=-6(7/80)^2$.  No extension-field affine equivalence has
been substituted for $F$ descent.

The depressed asymmetric $x$ has $q\ne0$ and $s\ne0$, whereas a
reflection-symmetric $x$ must be odd about its only possible center,
which is zero in depressed coordinates.  Thus the parity and asymmetric alternatives
are distinct.  The split $v=0$ or $v\ne0$ is exhaustive.  This completes the coefficient
classification; the orbit and field conclusions are proved next.

The algebraic certificates used in this proof have a precise and limited
role.  Their predicates reconstruct \eqref{eq:exact-parameter-predicate},
form the rows by the substitutions just defined, and multiply every
integer multiplier by its row.  Acceptance requires the entire coefficient
vector of each sum to equal its stated target, together with the full
list of four ordinary identities and the boundary identity.  A successful
check therefore supplies polynomial identities over $\Z$; evaluating
them proves the universal implications used above.  It does not rely
on a finite-field basis, a selected matrix minor, or the number of
equations versus unknowns.  The expanded row and multiplier vectors are
appendix data in the accompanying exact sources.  Their recursive
definitions, division boundaries and inference to every characteristic-zero
solution have been given here so that the finite arithmetic and the
universal proof can be examined separately.

\section{Descent, field arithmetic, and orbit counts}
\label{sec:field-descent}

After monic depression, any further weighted affine equivalence has zero
translation, by comparison of the $t^4$ coefficient; the monic leading
term then fixes the weighted scale.  It is therefore exactly
\eqref{eq:shape-weights} with $\eta\in F^*$.  On the parity locus this
fixes $J=w/u^2$, $P=p/u$, and $R_0=r/u^2$, while replacing $u$ by
$\eta^{-2}u$.  Hence equal $J$ values give equivalent triples if and
only if their $u$ values differ by an $F$-square.  Different $J$ values
cannot merge.  The root-free inverse of
\eqref{eq:parity-coefficient-map} supplies every $u\in F^*$ in each
component.  Together with the asymmetric descent
\eqref{eq:root-free-alpha}--\eqref{eq:asymmetric-descent}, this proves
\eqref{eq:F-orbit-set}.

Over an algebraic closure, put $u=1$ by choosing $\eta^2=u$.
The remaining transformations are $\eta=\pm1$.  The minus sign fixes
each of the $15$ parity residual points and exchanges the two asymmetric
points.  More explicitly, if $z^2=-6$, these two points are
\begin{equation}\label{eq:asymmetric-geometric-points}
\begin{gathered}
 (p,r,u,w)=\left(\frac7{30},\frac{93}{8000},1,\frac{37}{1200}\right),\\
 (q,s,v)=\pm z\left(\frac3{800},\frac{131}{1800000},\frac7{80}\right).
\end{gathered}
\end{equation}
with a common choice of sign.  Both have original norm
$-1/(2^{39}3^{12})$.  They also follow directly from the rational model
\eqref{eq:asymmetric-centered-model}, so their existence is not inferred
from elimination alone.  The parity algebra contributes $15$ distinct
points, exactly two of zero norm; the asymmetric argument is exhaustive
even before $G\ne0$ is imposed.  Thus the chart has $17$ distinct residual
points and $15$ distinct targets.  The sign action gives $13+1=14$
geometric target orbits.  This proves the remaining assertions of
Theorem~\ref{thm:classification}.  It is a statement about geometric
support: reducedness of the parity quotient does not establish transverse
reducedness or length $17$ for the full residual ideal.

\begin{corollary}[Arithmetic of the coefficient field]\label{cor:field-counts}
The polynomial $\Theta_{12}$ is irreducible over $\Qq$, $\Qq(\ii)$,
and $\Qq(\sqrt{-3})$, and has exactly two real roots.  There are seven
weighted affine orbits over $\mathbb R$ and fourteen over $\mathbb C$.
For arbitrary $F$, writing $n_F=\#\Theta_{12}(F)$, the number of
$F$-valued nonzero-norm points of the $u=1$ chart is
\begin{equation}\label{eq:uone-F-point-count}
 1+n_F+2\,\mathbf1_{\{-6\in(F^*)^2\}}.
\end{equation}
This chart-point count is distinct from the orbit-set description
\eqref{eq:F-orbit-set}.
\end{corollary}

To justify irreducibility, the degree-$12$ reduction of $\Theta_{12}$ is
irreducible modulo $7$ and modulo $53$.  These exact tests use the
finite-field criterion
\[
 T^{p^{12}}\equiv T\pmod {\overline\Theta_{12}},\qquad
 \gcd(\overline\Theta_{12},T^{p^6}-T)=
 \gcd(\overline\Theta_{12},T^{p^4}-T)=1
 \quad(p=7,53).
\]
The leading coefficient is $2^{57}3^{13}$, a unit at both primes.
The factorizations
\[
 7=(2+\sqrt{-3})(2-\sqrt{-3}),\qquad
 53=(7+2\ii)(7-2\ii)
\]
give primes of residue degree one in $\Qq(\sqrt{-3})$ above $7$
and in $\Qq(\ii)$ above $53$.  Reduction modulo $7$ therefore proves
irreducibility over $\Qq$ and over $\Qq(\sqrt{-3})$; reduction modulo
$53$ proves it over $\Qq(\ii)$.  Indeed, a monic proper factor is
integral at a prime above the chosen rational prime: the polynomial is
monic over that local ring after division by its unit leading coefficient,
so its roots and the factor coefficients are integral.  A factor therefore
reduces with its degree preserved, contradicting irreducibility over the
residue field $\mathbb F_p$.  This explains why a possible denominator in
a characteristic-zero factor cannot evade the test.

For the real assertion form the Sturm sequence
$S_0=\Theta_{12}$, $S_1=\Theta_{12}'$,
$S_{k+1}=-\operatorname{rem}(S_{k-1},S_k)$, allowing positive rational
rescalings.  The exact rational sequence in the support has a variation
drop of two from $-\infty$ to $+\infty$, and a drop of one on each of
\begin{equation}\label{eq:theta-real-intervals}
 \left(\frac{462549}{268435456},\frac{3700393}{2147483648}\right),
 \qquad
 \left(\frac{312088443}{2147483648},\frac{78022111}{536870912}\right).
\end{equation}
There are no endpoint zeros.  These exact sign tests prove that there are
precisely two real roots and that each interval isolates one.  Polynomial
coordinate maps lift both to actual nonzero-norm real sources.  There are
therefore three real parity invariant types, each with two real
squareclasses, and one asymmetric orbit, giving seven.  Over $\mathbb C$
every nonzero scalar is a square, giving fourteen.  In general the
asymmetric equations in the $u=1$ chart have two $F$-points precisely
when $-6$ is a square in $F$, proving \eqref{eq:uone-F-point-count}.
For instance its rational $u=1$ chart has no asymmetric point, although
the rational asymmetric model at $u=-6$ exists.

Finally irreducibility over the three named number fields excludes their
$\Theta_{12}$ roots.  Equation \eqref{eq:parity-component-table} then gives
\eqref{eq:symmetric-shape}, proving
Corollary~\ref{cor:gaussian-classification}.  Thus its printed proof uses
the parity-ideal equality and this field-arithmetic argument.  The earlier
$\K$-specific proof is retained in the support as an alternative route.
Conversely any $F$-root of
$\Theta_{12}$ lifts with nonzero norm to a different invariant type, so
the absence of such roots is necessary as well as sufficient for that
two-shape statement.  These larger-field polynomial sources do not by
themselves satisfy Gaussian-integral specialization or exact radical-order
conditions; the optimization below continues to use $\K=\Qq(\ii)$.

\subsection{Exact parity coordinate maps}
\label{sec:coordinate-maps}

Here are complete rational data for the coordinate maps in the theorem.
The coefficient vector of $\Theta_{12}$, in descending degree order, is
\begin{equation}\label{eq:T12-data}
\begin{gathered}
 (229766158998662761414656,\ -21540577406124633882624,\\
 -1296423640183427039232,\ -50468414945708998656,\\
 -1414825311782043648,\ -31335359837110272,\ -553605446762496,\\
 -6500558831616,\ -43698880512,\ -150958080,\ -158976,\ 432,\ 1).
\end{gathered}
\end{equation}
Put
\begin{equation}\label{eq:theta-coordinate-denominators}
 \mathfrak P_\Theta(J)=\frac{\sum_{j=0}^{11}a_jJ^j}{2104688805789888},
 \qquad
 \mathfrak R_\Theta(J)=\frac{\sum_{j=0}^{11}b_jJ^j}{151537594016871936}.
\end{equation}
The following rows list the integer numerators in ascending degree order:
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r@{\quad}r@{\qquad}r}
\toprule
$j$&$a_j$&$b_j$\\
\midrule
0&59499329625119&-192442254845099\\
1&115409742388155360&114545257015524912\\
2&39783258864412883712&159854488997998298112\\
3&4762888151083162140672&67852245717584318398464\\
4&-249187789128273457840128&13356931518700061759373312\\
5&-73984178433139021946290176&1310211063545870678721822720\\
6&-5362785075908046297784909824&77979034977536848068127752192\\
7&-285745812190071995805821042688&3666784698426377686810015825920\\
8&-12275459624673471663749612961792&137391085559984007341552607166464\\
9&-349010916046747356729100870877184&3649992358585720855091580550250496\\
10&-9130767238265180186873157654675456&70907671884731659996110962735185920\\
11&84084706712267895805431325787160576&-715072413491175773949252842456875008\\
\bottomrule
\end{tabular}
\end{center}
For a root $\theta$ of $\Theta_{12}$ these give exactly
$P=\mathfrak P_\Theta(\theta)$ and $R_0=\mathfrak R_\Theta(\theta)$.
Every denominator is a nonzero rational constant, so every root gives an
unambiguous point over its own coefficient field.  The remaining $D,C$
coefficients are then supplied by the displayed triangular reconstruction;
no additional root or coordinate division is required.

For completeness these component data also define the global polynomials
in \eqref{eq:parity-ideal-equality}.  The unique representatives of degree
at most $14$ are determined by
\begin{equation}\label{eq:coordinate-CRT}
\begin{array}{c|ccc}
 &J-1/48&J^2-J/96+7/9216&\Theta_{12}(J)\\ \hline
 P_{14}(J)&7/48&4J&\mathfrak P_\Theta(J)\\
 R_{14}(J)&1/256&J/18-5/1728&\mathfrak R_\Theta(J)
\end{array}
\end{equation}
where entries are congruences modulo the column polynomial.  The three
polynomials are pairwise coprime over $\Qq$; thus the Chinese remainder
theorem gives existence and uniqueness.  This specifies the same two
lexicographic coordinate rows as the exact ideal certificate.  Equivalently,
if the three monic factors are $f_i$, choose $\beta_i\in\Qq[J]$ with
$\beta_i(F_{15}/f_i)\equiv1\pmod {f_i}$ and put
$e_i=\beta_iF_{15}/f_i$.  Combine the three component entries against $e_i$
and take the remainder modulo $F_{15}$.  The $\beta_i$ are polynomial inverses
in $\Qq[J]/(f_i)$, computed by Bezout identities; they introduce no variable
denominator into the coordinate map.
These definitions permit direct reconstruction of both global maps from
the printed table, while the accompanying certificate retains their
expanded coefficients and every membership identity.

\subsection{The known torsion family and the extra square condition}
\label{subsec:nicholls-crosswalk}

The following calculation makes the known-family attribution explicit.
It constructs the symmetric example; completeness of the classification
requires the separate arguments above. Write $K=\mathbb Q(i)$ and take
$\ell\in K^*$. Nicholls~\cite[Example~3.2.2, pp.~46--47]{Nicholls2018}
describes the component with equations
\begin{equation}\label{eq:nicholls-component}
\begin{gathered}
A_{10}-A_{20}=0,\qquad A_{11}+6A_{20}-A_{22}=0,\qquad
A_{12}-6A_{20}+A_{22}=0,\\
A_{20}^2-\tfrac13 A_{20}A_{22}-\tfrac1{12}\lambda_2=0,
\qquad A_{21}+A_{22}=0,\qquad\lambda_1-\lambda_2=0.
\end{gathered}
\end{equation}
These are his symbolic equations~(3.47), with
$\lambda_2=12A_{20}^2-4A_{20}A_{22}$ in (3.48).
Set
\[
A_{20}=A_{10}=1,\qquad A_{22}=3-\ell/2.
\]
The six equations then give, without extracting any square root,
\[
A_{11}=-3-\ell/2,\quad A_{12}=3+\ell/2,\quad
A_{21}=-3+\ell/2,\quad \lambda_1=\lambda_2=2\ell.
\]
Thus the source quadratics $A_1(z)$ and $A_2(z)$ become
\begin{align*}
a_\ell(z)&=1+(-3-\ell/2)z+(3+\ell/2)z^2,\\
b_\ell(z)&=1+(-3+\ell/2)z+(3-\ell/2)z^2.
\end{align*}
With $k=-2\ell$, their common auxiliary polynomial is
\begin{equation}\label{eq:nicholls-auxiliary}
F_\ell(z)=a_\ell(z)^2+kz^4(z-1)
         =b_\ell(z)^2+kz(z-1)^4.
\end{equation}
For example, if $d=z(z-1)$, then $a_\ell-b_\ell=\ell d$ and
$a_\ell+b_\ell=2+6d$, while
$z^4(z-1)-z(z-1)^4=d(1+3d)$; these two equalities verify
\eqref{eq:nicholls-auxiliary} directly. The numerical example printed
after the source component is not needed for this identification.

To explain the passage to the polynomial Pell identity, temporarily
write $w^2=F_\ell(z)$ and rationalize
\[
\frac{(w-a_\ell)^4}{w-b_\ell}=U_\ell(z)+V_\ell(z)w.
\]
In the following formulas abbreviate $a=a_\ell$, $b=b_\ell$ and
$F=F_\ell$:
\begin{align*}
U_\ell&=\frac{(b-4a)F^2+(6ba^2-4a^3)F+ba^4}
                   {kz(z-1)^4},\\
V_\ell&=\frac{F^2+(6a^2-4ab)F+a^4-4ba^3}
                   {kz(z-1)^4}.
\end{align*}
The divisions are exact, with $\deg U_\ell\le7$ and
$\deg V_\ell\le5$. Taking the norm under $w\mapsto-w$ gives
\[
U_\ell^2-F_\ell V_\ell^2
=\frac{(-kz^4(z-1))^4}{-kz(z-1)^4}
=-k^3z^{15}.
\]
Consequently the polynomial lifts
\[
A_\ell(t)=t^{10}F_\ell(t^{-2}),\qquad
E_\ell(t)=t^{15}U_\ell(t^{-2}),\qquad
H_\ell(t)=t^{10}V_\ell(t^{-2})
\]
satisfy $E_\ell^2-A_\ell H_\ell^2=8\ell^3$.
The rationalization and polynomial lifts are an explicit comparison
with the source family, not formulas claimed to be printed in the
thesis. Polynomial identities remain meaningful without a
squarefreeness assumption; an interpretation in terms of a smooth
Jacobian requires that assumption separately.

For this specified lift, the extra condition $H_\ell-A_\ell=3x^2$
selects $\ell=-12$. Indeed, the left side is even and its leading
coefficient is~3, so after choosing the sign of $x$ we must have
$x=t^5+pt^3+rt$. Comparison of the coefficients of $t^8$ and $t^6$
forces
\[
p=-3-\frac{5\ell}{6},\qquad
r=3+\frac{5\ell}{6}+\frac{\ell^2}{9}.
\]
For this forced choice the remaining difference is
\[
H_\ell-A_\ell-3x^2
=\ell^2(\ell+12)
 \left(\frac{t^4}{18}-\frac{(\ell+3)t^2}{27}\right).
\]
As $\ell\ne0$, its $t^4$ coefficient forces $\ell=-12$.
Conversely this value makes the whole difference vanish. Recovering
$D=x^2-A_{-12}$ and $C=E_{-12}+4x^3-3xD$ gives
\begin{align*}
x&=t^5+7t^3+9t,\\
D&=8(t^8+8t^6+18t^4+12t^2-3),\\
C&=64(t^9+9t^7+27t^5+36t^3+18t),
\end{align*}
with $\mathcal Q=-13824$. This is exactly the member $\nu=-24$ of
\eqref{eq:symmetric-model}.

The previously used integral-coefficient precursor with norm $-8$ is
obtained by putting $c=4\sqrt3$ and applying
\[
(x,D,C)(t)\longmapsto
\bigl((2/c)x(ct),(2/c)^2D(ct),(2/c)^3C(ct)\bigr).
\]
Its further weighted rescaling by $(1+i)/2$ has norm~$i$.
The intermediate $c$ lies outside $K$: this last displayed change is
an algebraic-extension comparison with rational resulting coefficients,
not an identification of a single $K$-affine orbit or a removal of
$K$-squareclasses. It supplies explicit attribution for the symmetric
construction, without a claim that the constrained classification,
Gaussian minimization or their historical priority follows from the
thesis.

\section{Gaussian specialization and the sharp minimum}
\label{sec:optimization}

The classification concerns polynomial models. In this section we fix
$K=\mathbb Q(\mathrm i)$ and consider only $K$-defined models and
$K$-rational specializations. Models defined only over larger fields are
excluded from $\mathcal T$ by definition; no assertion is made about
Gaussian-integral outputs they might produce. We now impose arithmetic
conditions on the admitted outputs, and allow the model itself to change as the
height bound increases. This distinction matters: comparing two fixed
parametrizations would not suffice to prove the minimum theorem below.

For a nonzero complex number $w$, write
\[
 d(w)=\min\{j\geq1:w^j\in\Z[\ii]\},
\]
when this set is nonempty. An admitted output consists of nonzero
$x,A,C\in\Z[\ii]$ and chosen complex roots $y^2=A$, $z^3=C$ satisfying
$d(x)=1$, $d(y)=2$, and $d(z)=3$. Its residual and height are
\begin{equation}\label{eq:output-height}
 r=x+y-z,\qquad \operatorname{ht}(x,A,C)=\max\{|x|,|A|,|C|\}.
\end{equation}
Here and throughout, absolute value is complex modulus, not its square.
All signs, Gaussian units, complex root branches, and mixed real or nonreal
radicands are retained, subject to the exact-order conditions. In particular,
membership in a square-root or cube-root input class is not by itself the
assertion of exact order required here.
For example, if $C=g^3$ with $g\in\Z[\ii]$, the branch $z=g$ has order
one, while a branch $z=\omega g$ can have exact order three. The general
domain is defined by $d(z)$ itself. The noncubicity arguments below are
sufficient conditions ensuring that every branch in the constructed
families has order three; they do not replace the definition of the
minimization domain.

Let $\mathcal T$ be the admitted outputs obtained by $\K$-rational
specialization of all $\K$-polynomial models of the classified exact degrees
$(5,8,9)$ and nonzero constant norm $\mathcal Q$. Let $\mathcal F$ and
$\mathcal A$ denote its symmetric and asymmetric subclasses, respectively.
For such a class $\mathcal S$, define
\[
 \delta_{\mathcal S}(B)=
 \min\{|r|: (x,y,z)\in\mathcal S,\ \operatorname{ht}(x,y^2,z^3)\leq B,\ |r|>0\}
\]
when the set is nonempty. Different polynomial presentations of the same
output do not create additional values in this minimum. The classes allow
the constant norm, polynomial coefficients, affine parameter presentation,
and selected branches to vary with $B$.

\begin{theorem}\label{thm:sharp-minimum}
Put $\rho=21/10$ and
\[
 k=(2^{29}3^3)^{-1/5},\qquad k_{\mathcal A}=9/2^{21/5}.
\]
For all sufficiently large real $B$, the three minima above exist,
\begin{equation}\label{eq:sharp-minimum}
 \delta_{\mathcal T}(B)=\delta_{\mathcal F}(B)
   =kB^{-21/10}+O(B^{-9/4}),
 \qquad
 \delta_{\mathcal A}(B)\sim k_{\mathcal A}B^{-21/10}.
\end{equation}
Every minimizing output in $\mathcal T$ at a sufficiently large cutoff
has Gaussian unit norm, that is,
$\mathcal Q\in\{1,-1,\ii,-\ii\}$. The minimum in $\mathcal F$ then equals exactly
the minimum over its four unit models and their full admitted parameter
domains. These conclusions concern $\mathcal T$; they make no assertion
that its minimum is the unrestricted Gaussian radical minimum.
\end{theorem}

There are finitely many Gaussian radicand triples at each fixed cutoff,
and each has at most six root pairs. Thus nonemptiness implies existence
of an actual minimum, even though there are infinitely many model
presentations. The constructions below give nonemptiness at every
sufficiently large cutoff. Moreover, nonzero constant norm excludes zero
residuals in these classes. Indeed, for any $y^2=A$,
\begin{equation}\label{eq:branch-product}
 \mathcal Q=((x+y)^3-C)((x-y)^3-C)
 =\prod_{\epsilon=\pm1}\prod_{j=0}^2
       (x+\epsilon y-\omega^jz),\qquad \omega^3=1,\quad\omega\ne1.
\end{equation}
This identity applies to every branch; no irreducibility or independence
of radical automorphisms is assumed.
The factorization also explains the exponent. On the decaying branch,
the product of the three opposite-square-root factors has growth of degree
fifteen, while the two remaining same-square-root factors together have
degree six. The residual
therefore has degree $-21$. The largest radicand has degree ten, so its
height exponent is $21/10$. Proving that this mechanism gives the
minimum nevertheless requires the arithmetic and uniformity arguments
below; the degree calculation by itself gives neither the sharp
constant nor control of varying models.

\subsection{The arithmetic domain of the symmetric unit models}

Use $\tau$ for the parameter in the symmetric formula
\eqref{eq:symmetric-model}, and write $x_\nu=X_\nu,D_\nu,C_\nu$
for its polynomials. For a Gaussian unit $\nu$, all coefficients are
Gaussian integral. Conversely, $x_\nu(\tau)\in\Z[\ii]$ with
$\tau\in\K$ forces $\tau\in\Z[\ii]$. Here is the valuation argument,
including its cancellation boundary. The three coefficients of
$x_\nu$ in degrees $5,3,1$ are
$576\nu^{-2},-168\nu^{-1},9$. At a Gaussian prime other than
$1+\ii$ or $3$, the leading coefficient is a unit. If the parameter has
negative valuation, the degree-five term has uniquely smallest valuation,
which is negative. Such a sum cannot be integral. The prime $3$ is inert,
and the three coefficient valuations there are $(2,1,2)$. For parameter
valuation $-\ell<0$, the values $2-5\ell,1-3\ell,2-\ell$ again have a unique negative
minimum at the first term.

At $\pi=1+\ii$ the coefficient valuations are $(12,6,0)$. For $\ell=1,2$
the linear term has uniquely smallest negative valuation; for $\ell\geq4$
the degree-five term does. For $\ell=3$ all three terms have valuation $-3$.
After removing this common uniformizer power, each reduces to $1$ in
$\Z[\ii]/(\pi)=\mathbb F_2$. Their sum is $1$, so cancellation does not
raise the valuation. No negative prime valuation of $\tau$ is possible.
This proves the full rational integrality domain
\begin{equation}\label{eq:symmetric-domain}
 \{\tau\in\K:x_\nu(\tau),A_\nu(\tau),C_\nu(\tau)
       \in\Z[\ii]\}=\Z[\ii]\qquad(|\nu|=1).
\end{equation}

Every nonzero parameter in this domain has the required exact orders.
To give a proof uniform over the four units, put $\rho_\tau=|\tau|\geq1$.
Triangle inequalities on the displayed coefficients give
\begin{align}\label{eq:unit-bounds}
 399\rho_\tau^5&\leq|x|\leq753\rho_\tau^5,& |D|&\leq151009\rho_\tau^8,\notag\\
 |A|&\geq246656\rho_\tau^{10},&
 509136\rho_\tau^9&\leq|C|\leq1260336\rho_\tau^9.
\end{align}
For example, the lower bound for $A$ follows by subtracting the moduli
of its five lower terms from $331776\rho_\tau^{10}$ and using $\rho_\tau\geq1$;
the sum subtracted is at most $85120\rho_\tau^8$. These estimates already show
that all three radicands are nonzero.

If $A=a^2$ for a Gaussian integer $a$, the Pell identity gives
$(E-aH)(E+aH)=\nu^3$. Both factors would be Gaussian units, and
therefore $|E|\leq1$. In contrast, $E=C-4x^3+3xD$ and
\eqref{eq:unit-bounds} give
\[
 |E|\geq399(4\cdot399^2-3\cdot151009)\rho_\tau^{15}
             -1260336\rho_\tau^9
       \geq72066687\rho_\tau^{15}>1.
\]
Thus $A$ is not a Gaussian square.

If $C=\gamma^3$ for a Gaussian integer $\gamma$, set
$\mu=\gamma^2-2x\gamma$, $\Pi=D+\mu$, and
$\Upsilon=D^2-\mu D+\mu^2+6x\gamma^3$.
Expanding the product gives the exact factorization
\begin{equation}\label{eq:cube-factorization}
 \Pi\Upsilon=\mathcal Q.
\end{equation}
Here $\Pi=\varepsilon$ and $\Upsilon$ would be units. Substitution of
$D=\varepsilon-\mu$ gives
\[
 \Upsilon=3\gamma^2(\gamma^2-2x\gamma+4x^2)
          -3\varepsilon(\gamma^2-2x\gamma)+\varepsilon^2.
\]
The bounds on $C$ imply $79\rho_\tau^3<|\gamma|<109\rho_\tau^3<|x|/3$. Consequently
$|\gamma^2-2x\gamma+4x^2|>3|x|^2$ and
$|\gamma^2-2x\gamma|<(7/3)|x\gamma|$, whence
$|\Upsilon|>9|x\gamma|^2-7|x\gamma|-1>1$, a contradiction. Thus $C$ is not a Gaussian
cube either. Square roots have exact order two. If a cube root also had
its square Gaussian integral, its square and cube would place the root
in $\K$; its integrality would then place it in $\Z[\ii]$, contradicting
noncubicity. All six root pairs therefore have exact orders $(2,3)$.
The parameter $\tau=0$ is excluded because $x=C=0$.

\subsection{A worked specialization}
For $\nu=1$ and $\tau=1$, the displayed model gives
\[
 x=417,\qquad D=-77087,\qquad A=250976,\qquad C=-592176,\qquad\mathcal Q=1.
\]
Choose the real branches $y=-\sqrt{250976}$ and $z=-\sqrt[3]{592176}$.
Since $500^2<A<501^2$ and $83^3<592176<84^3$, neither selected root is
a Gaussian integer; the exact-order argument above gives orders $2,3$.
The signed residual has the certified enclosure
\[
 \frac{61059500032111944}{10^{30}}
 <417-\sqrt{250976}+\sqrt[3]{592176}
 <\frac{61059500032111945}{10^{30}}.
\]
In particular its modulus is about $6.10595\cdot10^{-14}$, and the height
is $592176$. To recover the enclosure without floating-point assumptions,
take $D_*=2^{128}$, bracket each positive root between its two consecutive
$D_*^{-1}$ grid points using the integer square and cube inequalities,
and subtract the resulting intervals. The exact endpoint integers are in
the accompanying small example record. This instance illustrates the
norm-product mechanism; the all-height theorem uses the separate uniform proof.

\subsection{Uniform control over the entire symmetric class}

For a general symmetric model the center value $\nu=D(\text{center})$
lies in $\K^*$ and satisfies $\nu^3=\mathcal Q$. At an admitted
specialization, $D=x^2-A$ and the formula for $\mathcal Q$ show that
$\mathcal Q\in\Z[\ii]$. Since $\nu$ is integral over the integrally
closed ring $\Z[\ii]$, it follows that
\begin{equation}\label{eq:delta-integral}
 \nu\in\Z[\ii]\setminus\{0\},\qquad |\nu|\geq1.
\end{equation}
The symmetric classification retains every field squareclass. We do not
normalize $\nu$ to one by a $\K$-rational square root. Instead, choose
either complex square root $\varrho$ of $\nu$ solely for analytic
comparison, and put $\xi=\tau/\varrho$. The explicit formulas give
\begin{equation}\label{eq:analytic-scaling}
 x_\nu(\tau)=\varrho x_1(\xi),\quad
 A_\nu(\tau)=\nu A_1(\xi),\quad
 C_\nu(\tau)=\varrho^3C_1(\xi).
\end{equation}
In the general formula the leading term of $A_\nu$ is
$331776\nu^{-4}\tau^{10}$; its unit-only simplification cannot be
used here. Division of selected roots by $\varrho$ maps the complete root
graph to the unit model and divides the residual by $\varrho$.
This is an identity over $\mathbb C$, not a change in the arithmetic
parameter domain or an assertion that $\varrho\in\K$.
In particular, we do not require every complex parameter in the
comparison model to yield integral radicands. For a lower bound it is
legitimate to consider this larger root graph: each admitted arithmetic
output maps to a point on it. For the upper bound we return to the
explicit Gaussian parameter domain proved above. These two uses of the
comparison model have different quantifiers.

For a fixed radius $R_0$, the set
\[
 \{(\xi,y,z):|\xi|\leq R_0,\ y^2=A_1(\xi),\ z^3=C_1(\xi)\}
\]
is closed and bounded, hence compact. Polynomial values on the disk,
and therefore their roots, are bounded. Equation
\eqref{eq:branch-product} with norm one excludes every zero of
$x_1(\xi)+y-z$, including at parameters where an auxiliary radicand
vanishes. Its modulus has a positive minimum on this entire graph.
Since $|\varrho|\geq1$, a sequence of symmetric admitted residuals tending
to zero must therefore have $|\xi|\longrightarrow\infty$.

We next compute the branch behavior uniformly in complex direction.
Write $a=576$, $b=-110592$, and $a_{10}=331776=a^2$. Outside a fixed disk,
choose the convergent power-series square root with $y_0/x_1\to-1$.
Then
\[
 \mathfrak t=x_1+y_0=\frac{D_1}{x_1-y_0}
      =-96\xi^3(1+O(\xi^{-2})).
\]
The cube root $z_0\sim-96\xi^3$ is likewise defined by the power series
at one. All these series are convergent outside one disk, which makes
their estimates uniform in the argument of $\xi$. The norm identity gives
\[
 1=(\mathfrak t-z_0)(\mathfrak t-\omega z_0)(\mathfrak t-\omega^2z_0)
                  ((x_1-y_0)^3-C_1).
\]
The last factor is $8a^3\xi^{15}(1+O(\xi^{-2}))$ and the product of the
middle two factors is $3\cdot96^2\xi^6(1+O(\xi^{-2}))$. Hence, with
$c_{\rm r}=1/(6\cdot576\cdot110592^2)$,
\begin{equation}\label{eq:symmetric-asymptotics}
 |r_1(\xi)|=c_{\rm r}|\xi|^{-21}(1+O(|\xi|^{-2})),\qquad
 |A_1(\xi)|=a_{10}|\xi|^{10}(1+O(|\xi|^{-2})).
\end{equation}
This is the unique branch tending to zero: the other two cube roots on
the same square-root branch give nonzero leading terms of degree three;
on the other square-root branch, $x_1-y_0\sim2a\xi^5$ dominates every
cube root. Thus the other five residuals grow at least proportionally
to $|\xi|^3$. In particular they cannot intervene in a sequence tending
to zero.

For the small branch at any admitted height at most $B$,
$B\geq|\nu|\,|A_1(\xi)|$. Combining this with
\eqref{eq:analytic-scaling}--\eqref{eq:symmetric-asymptotics} yields
\begin{equation}\label{eq:symmetric-uniform-lower}
 B^\rho|r_\nu|
 \geq k|\nu|^{13/5}(1+O(|\xi|^{-2})),\qquad
 k=c_{\rm r}a_{10}^\rho=\frac{6}{10616832^{2/5}}.
\end{equation}
The implied constant is independent of the model, norm, and presentation:
all expansions belong to the one fixed unit model. The preceding
compactness argument explains why this estimate applies to every
potential minimizing sequence once an upper bound tending to zero is
available.

\subsection{Filling every height cutoff from below}

The two successive square-root choices below are a below-cutoff variant
of the classical Bambah--Chowla construction, as presented by
Shiu~\cite[p.~1, equation~(1)]{Shiu2019}, applied here to the particular
polynomial height and residual; no new theorem on gaps between sums of
two squares is asserted.

We now supply that upper bound with its error term. Let
$R_B=(B/a_{10})^{1/10}\geq8$, $L_B=\lfloor R_B^2\rfloor$, and $N_B=L_B-1$.
For an integer cutoff, $L_B$ can equivalently be found as the largest
integer with $a_{10}L_B^5\leq B$. Define
\[
 n_B=\lfloor\sqrt N_B\rfloor,\qquad
 m_B=\lfloor\sqrt{N_B-n_B^2}\rfloor,\qquad
 \tau=n_B+\ii m_B,\qquad \Sigma=n_B^2+m_B^2.
\]
Since $N_B-n_B^2\leq2n_B$, the second floor gives
\[
 0\leq N_B-\Sigma\leq2m_B\leq2\sqrt{2n_B},\qquad
 \Sigma\leq R_B^2-1,\qquad
 0\leq R_B^2-\Sigma<2+2\sqrt2 R_B^{1/2}.
\]
Thus $|\tau|/R_B=1-O(R_B^{-3/2})$ and $|\tau|\geq7$.
This elementary two-square-root construction is the only approximation
to a circle needed here.

The coefficient bound for the four unit models is
\[
 |A_\nu(\tau)|\leq a_{10}|\tau|^{10}+85120|\tau|^8
                    =a_{10}\Sigma^4(\Sigma+\theta),\qquad
 \theta=85120/a_{10}<1/3.
\]
For $|\tau|\geq6$, \eqref{eq:unit-bounds} shows that $|A|$ exceeds
both $|x|$ and $|C|$: for the latter comparison it suffices that
$246656|\tau|>1260336$. Hence $A$ determines the height and
\begin{equation}\label{eq:below-cutoff}
 \operatorname{ht}(x,A,C)\leq a_{10}(R_B^2-1)^4(R_B^2-1+\theta)<a_{10}R_B^{10}=B.
\end{equation}
The negative margin of one in $N_B=L_B-1$ absorbs the lower polynomial
terms; rounding to a nearby lattice radius without this margin would
not prove the required inequality. Equations
\eqref{eq:symmetric-asymptotics} and \eqref{eq:below-cutoff} give
\begin{equation}\label{eq:unit-upper}
 \delta_{\mathcal F}(B)\leq
 kB^{-\rho}(1+O(R_B^{-3/2}))
       =kB^{-21/10}+O(B^{-9/4}).
\end{equation}
The construction uses genuine Gaussian inputs by
\eqref{eq:symmetric-domain} and the exact-order proof above.

If nonunit symmetric minimizers existed at arbitrarily large cutoffs,
choose such a sequence. Its residuals tend to zero by
\eqref{eq:unit-upper}, so compactness forces $|\xi|\to\infty$ and the
small branch. A nonunit Gaussian $\nu$ has $|\nu|\geq\sqrt2$.
Equation \eqref{eq:symmetric-uniform-lower} would therefore give
\[
 \liminf B^\rho\delta_{\mathcal F}(B)
       \geq k2^{13/10}>k,
\]
contradicting \eqref{eq:unit-upper}. Every sufficiently large minimizer
thus has unit $\nu$, and the minimum is exactly the four-unit minimum.

For the lower error bound it remains to justify the scale of a winning
parameter. Unit minimizers leave every fixed parameter disk by compactness.
Their residual is bounded below by a positive multiple of
$|\tau|^{-21}$, whereas \eqref{eq:unit-upper} bounds it above by a
constant multiple of $R_B^{-21}$. Thus $|\tau|\geq c_0R_B$.
The lower bound for $|A|$ gives $|\tau|\leq c_1R_B$. Only after this
comparison may the expansion error at a winning parameter be replaced
by $O(R_B^{-2})$. Applying \eqref{eq:symmetric-uniform-lower} gives
\[
 k-O(B^{-1/5})\leq B^\rho\delta_{\mathcal F}(B)
                  \leq k+O(B^{-3/20}).
\]
Together these estimates prove the asserted symmetric remainder.
The construction and proof work directly for real $B$; alternatively,
integer nesting changes the normalized scale by only $O(B^{-1})$.
No optimality of the remainder exponent is claimed.

\subsection{The asymmetric orbit and the strict constant gap}

Write $x_*(n),D_*(n),C_*(n)$ for the compact model
\eqref{eq:asymmetric-model}, of norm $27$. Every output in
$\mathcal A$ has the form
\[
 x=\lambda x_*(n),\quad A=\lambda^2A_*(n),\quad
 C=\lambda^3C_*(n),\qquad \lambda\in\K^*,\quad n\in\K,
\]
with its admitted roots scaled by $\lambda$; an invertible
$\K$-affine parameter substitution has been absorbed into $n$.
The arithmetic conditions are still imposed on these outputs. In
particular, nonunit scales are allowed to clear parameter denominators.

Integrality forces $27\lambda^6\in\Z[\ii]$. At every Gaussian prime
other than $3$ this gives $\operatorname{val}_{\mathfrak p}(\lambda)\geq0$. At the inert prime $3$ it
gives $3+6\operatorname{val}_{3}(\lambda)\geq0$, and the integer valuation again satisfies
$\operatorname{val}_{3}(\lambda)\geq0$. Thus
\begin{equation}\label{eq:asymmetric-scale}
 \lambda\in\Z[\ii]\setminus\{0\},\qquad |\lambda|\geq1,
 \qquad |\mathcal Q|=27|\lambda|^6\geq27.
\end{equation}
This obstruction is independent of parameter presentation.

We need only a tail of positive integer parameters for the upper bound.
For real integers $n\geq4$, coefficient inequalities give
\[
 10n^5<x_*<22n^5,\quad
 162n^8<|D_*|<350n^8,\quad
 433n^9<|C_*|<591n^9,\quad
 117n^{10}<A_*<395n^{10},
\]
with $D_*<0$ and $C_*<0$. For a polynomial
$p(n)=a_\mu n^\mu+\sum_{j<\mu}a_jn^j$, the elementary bound
\[
 \left|\frac{p(n)}{n^\mu}-a_\mu\right|
       \leq\sum_{j<\mu}|a_j|4^{j-\mu}\qquad(n\geq4)
\]
gives these inequalities directly from the displayed model and
$A_*=x_*^2-D_*$. After division by the indicated leading power, the
bound only improves as $n$ increases. Thus no finite sample of parameters
is being used to justify the whole integer tail. If $A_*$
were a Gaussian square, the factors $E\pm\sqrt{A_*}H$ would be
Gaussian integers of product $27$, giving $|E|\leq14$; their moduli
have product $27$ and each is at least one. But
$E=C_*-4x_*^3+3x_*D_*<-4x_*^3<-4000n^{15}$. Thus $A_*$ is not a square.
If $C_*=\gamma^3$ with $\gamma=a+\ii b\in\Z[\ii]$, reality gives
$b(3a^2-b^2)=0$, hence $b=0$ and $\gamma<0$. Then
$\mu=\gamma^2-2x_*\gamma>0$, and the second factor in
\eqref{eq:cube-factorization} satisfies
\[
 \Upsilon\geq D_*^2-6x_*|C_*|
       >26244n^{16}-78012n^{14}>27.
\]
Both factors are nonzero integers of product $27$, an impossibility.
These parameters therefore give genuine inputs and, by nonzero norm,
strictly positive residual modulus.

For the lower bound across the orbit, use the compact root graph of
the fixed norm-$27$ model exactly as before. It has no zero residual
anywhere, so \eqref{eq:asymmetric-scale} forces $|n|\to\infty$ for
any sequence of orbit residuals tending to zero. At infinity,
$x_*\sim16n^5$, $D_*\sim-256n^8$, $C_*\sim-512n^9$.
The square-root branch near $-x_*$ gives $\mathfrak t=x_*+y_0\sim-8n^3$;
choose $z_0\sim-8n^3$. The same factorization as above now yields
\begin{equation}\label{eq:asymmetric-asymptotics}
 |r_*(n)|=\frac9{2^{21}}|n|^{-21}(1+O(|n|^{-1})),\qquad
 |A_*(n)|=256|n|^{10}(1+O(|n|^{-1})).
\end{equation}
For example, the two nonclose cubic factors have leading product
$3\cdot8^2n^6$, the opposite-square factor has leading term
$8\cdot16^3n^{15}$, and division of $27$ by their product gives
$9/2^{21}$. All errors are uniform outside a disk. The other five
branches grow at least proportionally to $|n|^3$.

Since $B\geq|\lambda|^2|A_*(n)|$, every potentially winning sequence
therefore satisfies the uniform estimate
\begin{equation}\label{eq:asymmetric-lower}
 B^\rho|\lambda r_*(n)|
 \geq k_{\mathcal A}|\lambda|^{26/5}(1+O(|n|^{-1})).
\end{equation}
Its error does not depend on $\lambda$. Positive integer parameters
with $\lambda=1$ give the reverse asymptotic: their heights satisfy
$B_n\sim256n^{10}$ and $B_{n+1}/B_n\to1$. These heights are eventually
increasing because the leading positive degree-ten term dominates their
differences. Choosing the largest such $n$ below a cutoff gives
$B_n/B\to1$. Equation \eqref{eq:asymmetric-asymptotics} then proves
$\delta_{\mathcal A}(B)\sim k_{\mathcal A}B^{-\rho}$.
The same contradiction argument also makes every sufficiently large
orbit minimizer have unit $\lambda$: a nonunit has modulus at least
$\sqrt2$, producing the fixed factor $2^{13/5}>1$ in
\eqref{eq:asymmetric-lower}.

Finally,
\[
 \left(\frac{k_{\mathcal A}}k\right)^5=2^8 3^{13}>1.
\]
The Gaussian-field classification, Corollary~\ref{cor:gaussian-classification}, gives
$\delta_{\mathcal T}(B)=\min\{\delta_{\mathcal F}(B),
\delta_{\mathcal A}(B)\}$. The two asymptotics and this strict gap imply
$\delta_{\mathcal T}(B)=\delta_{\mathcal F}(B)$ at every sufficiently
large cutoff, not merely along a subsequence. Symmetric unit dominance
then proves the assertion about every minimizing output and completes
the proof of Theorem~\ref{thm:sharp-minimum}.

The degree and constant-norm restrictions are essential to this conclusion.
An isolated Gaussian triple has not been shown to enter $\mathcal T$
merely because its branch product is a unit, and models of higher degree
or nonconstant norm are outside the classification used in the proof.

\section{Scope, further extensions, and assurance}
\label{sec:assurance}

\subsection*{Scope and further directions}
The classification is over an arbitrary characteristic-zero field $F$
for the exact degrees $(5,8,9)$ and nonzero constant norm. Its symmetric
invariants are $1/48$ and the $F$-roots of $\Theta_{12}$, with each
invariant retaining all $F$ squareclasses; the asymmetric sources form
one weighted affine orbit. The full $u=1$ chart has seventeen distinct
residual geometric points, fifteen with nonzero norm, and gives fourteen
source orbits over $\mathbb C$. Only the parity algebra is proved reduced
of dimension~15; no length or reducedness statement about the full
residual scheme is made. The norm-zero fibers, empty denominator fiber,
projection-only factor and exceptional determinant locus are checked
explicitly rather than discarded. The two-type conclusion holds when
$\Theta_{12}$ has no $F$-root, in particular over
$K=\mathbb Q(\mathrm i)$. The minimum theorem concerns all
genuine Gaussian specializations of that complete polynomial class,
allowing models and norms to vary. Its exact minimal-order condition is
imposed on the selected roots, with all branches retained. No assertion
about the unrestricted Gaussian radical minimum, isolated triples without
a polynomial presentation, Gaussian outputs from the additional
number-field sources, higher polynomial degrees, or nonconstant
norms follows. The remainder exponent $9/4$ is not asserted optimal.
The unrestricted mixed-radical minimum remains open; the present
classification does not supply its sharp exponent or constant. Higher-degree classification and a corresponding
uniform optimization would require additional mathematics.

\subsection*{Research standard, status and verification}
Preparation and assurance reporting follow AIM-R v2.6 Accepted,
adopted 22 October 2026~\cite{AIMR26}. The principal results retain
\emph{candidate} status under that standard. The proof consists of
the written reconstruction, normalization and field descent, exact
polynomial identities and ideal equality in the classification, and the uniform analytic
and arithmetic arguments in the minimum theorem. The finite
certificates support the displayed coefficient implications and both
containments in the parity-ideal equality; they
do not replace the written exceptional-chart coverage, descent,
compactness or varying-model arguments.

The accompanying Verification and Reproducibility Report maps every
principal assertion to its exact mathematical premises and evidence.
Earlier proof-aware AI review examined the $K$ classification and
the uniform minimum at their recorded scopes. The extension to arbitrary
$F$ is supported by an exact parity-ideal certificate, independent
binding to the source equations, component checks in rational quotient
algebras, finite-field irreducibility constraints, exact Sturm calculations,
and a written descent argument. A separate standard-library checker
replays the new exact identities and rejects deliberately corrupted
inputs. These checks establish their stated finite predicates; their
connection to the universal classification is explained in the proof.
The printed Gaussian classification follows from the parity-ideal
equality and field arithmetic; the support maps that dependence explicitly.
The exact checks and AI reviews share mathematical definitions and proof
data and do not constitute independent discovery or formal proof.
The analytic minimum rests on the written uniform analytic and arithmetic
arguments. The report records the completed review and checking scopes.
Candidate status supplies no exemption from readable proofs or
inspectable support.

\subsection*{AI assistance and actual human assessment}
OpenAI GPT and Codex systems assisted with derivation, programming,
critical checking, literature comparison and exposition. Claude (Anthropic)
and GPT systems provided adversarial AI review of earlier drafts; the
accompanying report records the reviewed scopes and findings.
Robert Barritz selected the target and scope, commissioned the investigation
and its reviews, and is responsible for faithful presentation, release
decisions and correction handling. These leadership actions are distinct
from technical mathematical verification. The current records do not
establish a qualified human examination of the complete argument or a
formalization; neither is credited.

\subsection*{Tools and computational resources}
The decisive coefficient checks use sparse polynomials with exact integer
and rational arithmetic, implemented in Python. SymPy was used to discover
the new parity basis; its final certificate is replayed without a computer
algebra system.  Independent review also used Singular for ideal
recomputation and FLINT for exact certificate and component arithmetic;
those reviewer calculations are separately recorded. Modular calculations guided
the earlier discovery of identities; the certificates are accepted through
complete integer product equalities. No floating-point rank, numerical
residual sample or external AI service is needed to inspect those equality
checks. The written asymptotic arguments are separate. The support describes
the reference and alternative multiplication routes, dependencies, hard
resource limits and measured costs. Model inference costs were not measured.
The paper was typeset in \LaTeX; typesetting and file hashes provide no
mathematical assurance.

\subsection*{Reproducibility and supporting material}
The accompanying archive is
\texttt{GRS\_D5\_Support\_v1\_20261026.zip}. Its entry point is
\texttt{README.md}; its subordinate account is
\texttt{VERIFICATION\_AND\_REPRODUCIBILITY\_REPORT.md}.
It contains the exact statements and dependency matrix, the original
coefficient sources and certificates, the larger-field ideal-equality,
field-arithmetic and source-identity checks, byte-preserving restoration
instructions, and separately labelled identity, short-input and decisive
full-check routes. These routes are distinguished from the general proofs.
The archive identifies the source and article edition exactly, without
requiring access to AI conversations. The recorded executions and new
paper-entry tests are distinguished in that report; a checksum or extraction
check is never counted as a scientific replay.

\subsection*{Reuse and declarations}
Original article text, code and data are prepared under the author's
CC0~1.0 Universal policy, subject to the applicable rights and notices for
cited third-party material. The support retains those distinctions.

\subsection*{Corrections}
Robert Barritz is responsible for receiving and acting on material reports.
Reports should identify the edition and affected statement through
\url{https://tally.so/r/XxVr7O}. This address is printed here for use with a
downloaded copy. The AIM-R correction process preserves affected released
editions and links substantive corrections to them; its normal acknowledgement
and interim-status deadlines apply. A credible report that a load-bearing
argument cannot be followed is also a material report requiring examination.

\appendix
\section{Radical derivatives and the two phase identities}
\label{app:source-gates}

This appendix records consistency identities for the radical functions of
these polynomial models. They are not additional inputs to Theorems~\ref{thm:classification}
and~\ref{thm:sharp-minimum}, and no additional construction-entry condition
is inferred from them. The reduction used in the paper is reversible at the polynomial-source
level. For clarity, we record how the radical identities behave at
ramified or repeated fibers. On a local radical curve, with primes
denoting differentiation in the original parameter, the unsquared
first and second derivative identities are
\begin{align}
 2yy'&=A',&
 2\bigl((y')^2+yy''\bigr)&=A'',\label{eq:square-jets}\\
 3z^2z'&=C',&
 6z(z')^2+3z^2z''&=C''.\label{eq:cube-jets}
\end{align}
They follow by differentiating $y^2=A$ and $z^3=C$, with the full second
chain rule. They are identities of meromorphic functions on the
normalization of each component of the radical curve, including its
places at infinity. With $a=1/t$ there, differentiation means
$d/dt=-a^2d/da$; the same first and second identities hold as
meromorphic identities. There is no division by $y,z$ or
their derivatives in the stated equations. At a ramified fiber, the
derivative $y'$ or $z'$ in the original parameter may have a pole; the whole
identities, rather than a separately inverted formula, are retained.
Repeated zeros and common roots are included in this statement; it
asserts no finite derivative value at a singular or ramified fiber.
Zero-radicand arithmetic specializations remain inadmissible in the
minimum theorem even when they are valid polynomial fibers.
An isolated arithmetic tuple is not assigned an artificial parameter
for this purpose. Its admission is the exact-order and branch
condition of Section~\ref{sec:optimization}.

The phase equations also have a whole-polynomial form. Put
\[
 f=-E/4,\qquad V=H/4,\qquad
 B_F=F[s_0]/(s_0^2+3),\qquad\omega=(-1+s_0)/2,
\]
where $s_0$ denotes the residue class of the indeterminate. The quadratic
\'{e}tale $F$-algebra $B_F$ has the involution $\sigma(s_0)=-s_0$.
If $\sqrt{-3}\in F$, this is the split algebra $F\times F$ and
$\sigma$ exchanges its factors. Thus no nontrivial $F$-automorphism
of the field $F(\sqrt{-3})=F$ is required. Define in $B_F[t]$
\[
 \Psi=\frac{f+3xV+s_0(f-xV)}4.
\]
Then both identities
\begin{align}
 \Psi\,\sigma(\Psi)&=V^3+\mathcal Q/64,
       \label{eq:phase-norm}\\
 \Psi-\omega\sigma(\Psi)&=(1-\omega)xV
       \label{eq:phase-difference}
\end{align}
hold. To verify the first, the Pell equation gives
$f^2-AV^2=\mathcal Q/16$, and hence
\[
 \Psi\sigma(\Psi)
  =\frac{(f+3xV)^2+3(f-xV)^2}{16}
  =\frac{f^2+3x^2V^2}{4}
  =V^3+\mathcal Q/64.
\]
The second is a formal algebraic identity for arbitrary $f,x,V\in F[t]$:
use $s_0(1+\omega)=-(1-\omega)$ and subtract the two displayed expressions.
Here the involution fixes $f,x,V$; no Pell equation is needed for
\eqref{eq:phase-difference}.  In contrast, \eqref{eq:phase-norm} uses the
displayed Pell identity.  No phase coefficient, radical, derivative,
common-root factor or resultant is inverted.  Both equations persist
after scalar extension and evaluation in either factor of a split
quadratic algebra, including the exceptional fibers of the original
source. They impose no additional restriction on the admitted arithmetic
domain.

An invertible affine parameter change carries
\eqref{eq:square-jets}--\eqref{eq:cube-jets} by the chain rule.
The weighted changes of the paper preserve all original polynomial
identities with their indicated weights. At arithmetic specialization,
the Gaussian-integral values and exact minimal orders are still
checked on the actual output. Thus field extension, analytic square
roots used for estimates, and coefficient division in the proof do
not silently enlarge the admitted arithmetic set.

\end{document}